\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Quadratic logarithms in the geometric sector of the four-state Potts model},pdfauthor={Yan Ru Pei},pdfkeywords={conformal field theory, critical phenomena, random-cluster model}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}

\newcommand{\ii}{\mathrm i}

\title{\bfseries Quadratic logarithms in the geometric sector\\of the four-state Potts model}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\date{Version 3, December 24, 2026\\[2pt]\small\DOI{10.5281/zenodo.25593850}}
\begin{document}
\maketitle
\begin{abstract}
We study the four-state endpoint of exact random-cluster
connectivities. For every fixed \(r\ge2\), a partition of \(2r+2\)
points into \(r\) shared clusters detects a quadratic logarithm in
spin \(r+1\) at dimension \(r^2/2+r+1\). We give an explicit
coefficient in a permutation-invariant test and a six-site example.
The result is conditional. We assume the ordinary radial expansions,
the form of the first scalar descendant family at generic parameters,
a locally uniform comparison of the separated laws and local estimates
at four states, and do not prove them here. A positive annular mass estimate
prevents decoupling at the first singular grade. A three-rate
collision then gives the logarithm without constructing a module
of stress insertions at four states. The point limits come from earlier
preprints of the author. For \(q<4\) they rest on a theorem on the loops
in the whole plane from a recent preprint of OpenAI, which we take as
given. It is not yet refereed. Its proof shares a step with an earlier
preprint of OpenAI, and a public audit disputes this step there. At
\(q=4\) they rest on a theorem of Averous, Duminil-Copin, He, Lammers
and Manolescu on the loops, in the form for the whole plane given by
Hansen and Manolescu. Neither of these two preprints is refereed yet.
\end{abstract}

\section{The observable}

Consider critical planar FK clusters on the square lattice. Mark
three points in each of two discs. On each side require two of the
marks to belong to a cluster \(A\) and the remaining mark to a
different cluster \(B\). Match the names across the discs. The event
specifies one block of four points and one of two. Under the assumptions
of Section~\ref{sec:data}, at \(q=4\) a spin-three component of its scaling density contains a term
proportional to \(T^2\exp(-5T)\), where \(T\) is the logarithmic
separation of the two discs. We compute this term by first varying
the parameter with the marks separated.

We use plane connectivity densities in unit two-point normalization
\cite{P,P4,HM,ADHLM}, which we take from preprints that have not been
refereed, see Section~\ref{sec:status}. A test is an integral against a smooth compactly
supported function of distinct points. Work in reciprocal charts
with all fixed test positions away from their centers. For \(m\)
inner marks multiply their coordinates by \(e^{-T+\ii\theta}\)
and the density by \(e^{-mdT}\), keeping the exterior in its
reciprocal frame with the corresponding primary weights. Use
\(\int_0^{2\pi}e^{-\ii j\theta}(\cdot)\,\dd\theta/(2\pi)\) for
spin \(j\). Pairings are bilinear, including after Fourier
projection. We take the lattice limit at fixed positions first.

\begin{theorem}[Conditional on the properties assumed in Section~\ref{sec:data}]\label{main}
Assume the properties listed in Section~\ref{sec:data}.
Then for each \(r\ge2\) there is an exact ordinary partition of
\(2(r+1)\) sites with \(r\) distinct shared clusters and a separated
test for which spin \(n=r+1\) has a nonzero coefficient of
\[
               T^2 e^{-(r^2/2+n)T}
\]
at \(q=4\). For the invariant test of Section~\ref{sec:test}
this coefficient is \(-r\lambda_r f^2/b_1\), in the notation
of \eqref{residue} and \eqref{coupling}. In the six-site example
it is \(f^2/(54b_1)\) for a suitable single assignment.
There is no higher logarithmic power in that tested term.
\end{theorem}

The conclusion concerns a continuum collision of marked clusters.
The scale \(T\) is varied after taking the mesh limit. A correction
in powers of the logarithm of the lattice spacing would concern a
different limit. The mark partition also carries more information
than an ordinary spin moment. Logarithmic sectors in Potts and loop
theories have been investigated in \cite{N,L}. Here the question is
whether the term survives on finitely many ordinary geometric marks.
There are two possible losses. A pole of an inverse Gram matrix can
be killed by its external vectors, and residues in a coalescing
group can cancel. Sections~\ref{sec:test} and~\ref{sec:limit}
deal with these in turn.

\subsection{What the result rests on}\label{sec:status}

\paragraph{Assumptions.}
Theorem~\ref{main} is conditional on the properties listed in
Section~\ref{sec:data}: the ordinary expansions with the
rates~\eqref{list}, their continuity and the common denominator bound
up to \(q=4\), the information on the generic levels, and the local comparison at four. We assume them,
and do not prove them here. In particular Lemma~\ref{mass}
and Proposition~\ref{nonzero} depend on them.

\paragraph{The plane densities.}
The densities for \(1\le q<4\) are taken from our paper
\cite[Theorem~3.1]{P}, which has not been refereed. It rests on
Theorem~1.1(ii) of a preprint of OpenAI~\cite{OAI2}, which we take as
given: the loops of the critical model in the whole plane converge to
a nested conformal loop ensemble. The explicit value of \(d\) also uses
there a theorem from a preprint of Miller and Yuan~\cite{MY}. These
two preprints have not been refereed either.

For \(q<4\) the proof in~\cite{OAI2} follows an earlier preprint of
OpenAI~\cite{OAI}, and both contain the same estimate, with the
number~(9.7). A public audit~\cite{Jardine}, carried out with AI
agents, concludes that the main theorem of~\cite{OAI} is not
established by the proof as written. The objection concerns this
estimate. The audit rates the finding critical, and reports that three
further AI checks tried to refute it and did not. The audit reports no
gap in the later manuscript, but notes that it could not check the
argument of Section~9 line by line. That the objection applies there
too is our own conclusion. AI readers examined the objection for us. The
first two agreed with the audit. The later ones did not, and neither do
we. Our reason is given in~\cite[Section~1.1]{P}. The estimate~(9.7) is
derived in our note~\cite[Sections~3--5]{Saving} from other statements
of~\cite{OAI}, which the note does not prove, and Section~6 of the note answers
the objection. The point is disputed, and Theorem~\ref{main} depends on it.
Our check does not replace peer review.

At \(q=4\) the densities are taken from our
paper~\cite[Theorem~1.2]{P4}, which has not been refereed. For the square
lattice it rests on one statement of the
preprint~\cite[Corollary~1.3]{HM} of Hansen and Manolescu: the loops in
the whole plane converge to a nested conformal loop ensemble. For the
square lattice they obtain this from a theorem of Averous, Duminil-Copin,
He, Lammers and Manolescu~\cite[Theorem~1.2]{ADHLM} on simply connected
domains, which is also from a preprint that has not been refereed. The
second statement of~\cite{HM} that is assumed in~\cite{P4}, a coupling of
the models on two graphs, is needed only for other lattices. The value
\(d=1/8\) also uses there a theorem of Chen and Xia~\cite{CX}, or instead
an estimate of Aru and Lupu~\cite{AL}. Both are from preprints that have
not been refereed. We take all of these as given.

The proof of Proposition~\ref{nonzero} uses that at \(q=4\) a density of
\(n\) marks is multiplied by \(|\lambda|^{-n/8}\) when all marks are
multiplied by \(\lambda\). For \(q<4\) this holds with \(d\) in place of
\(1/8\), by~\cite[Theorem~3.1]{P}. It passes to \(q=4\) by the continuity
which we assume.

\paragraph{What needs none of these.}
Lemma~\ref{cont}, the sufficient bound given after it, and the
calculations with the matrices \(K_n\), that is, the first limit
in~\eqref{residue} and \(\lambda_2=-1/108\), use only algebra and
complex analysis.

\paragraph{Change since version 2.}
Version~2 of December 23, 2026 said that the estimate~(9.7) is written out
in~\cite{Saving}. That note derives it from other statements of~\cite{OAI},
which it does not prove. The text above now says so. Nothing else has changed.

\paragraph{Changes since version 1.}
Version~1 of December 16, 2026 listed the properties of
Section~\ref{sec:data} without saying in the abstract that they are
assumed. It also did not say that the densities rest on preprints which
have not been refereed, or that a public audit disputes a step which the
proof of one of them shares with~\cite{OAI}. The abstract, this section, the wording of
Theorem~\ref{main} and Section~\ref{sec:data} now say so. The
references \cite{ADHLM,CX,AL,MY,OAI,OAI2,Jardine,Saving} are new, and journal
references were added. The content of the theorem
and its proof are the same.

\section{Radial data and local mass estimates}\label{sec:data}

Set
\[
 t=\frac{\pi}{\arccos(-\sqrt q/2)},\quad
 A_k(t)=\frac{k^2-(t-1)^2}{2t},\quad
 d(t)=\frac{(2-t)(3t-2)}{8t},\quad c(t)=13-6(t+t^{-1}).
\]
We take \(t\downarrow1\) along generic values, avoiding accidental
equalities of the rates used below. Write \(a=A_r(1)=r^2/2\).
In this paper a shared cluster meets both lists. A marked
cluster is free to travel anywhere in the plane. We assume the
properties of these densities that are listed in this section, and do
not prove them here.

\paragraph{Ordinary expansions.}
We assume finite-order expansions with polynomial factors in \(T\)
and rates
\begin{equation}\label{list}
 A_k(t)+\frac{tm^2}{2k^2}+j,\qquad
 k\ge r,\quad m\in\Z,\quad j\ge0\text{ integral}.
\end{equation}
The resulting spin differs from \(m\) by at most \(j\) with
the parity of \(j\). Only the upper list is needed. We assume
fixed-time continuity on separated tests through the endpoint,
and the common bounded-degree denominator estimate in
Lemma~\ref{cont} for these tests and their fixed derivatives.
At the lowest rate \(A_r\) we assume a simple positive leading
coefficient with a gap on separated patches. The ground labels
are cyclic orders on the \(r\) names, with their transitive
permutation action.

\paragraph{Generic levels.}
Only at generic \(t>1\) we assume the following character information.
In the permutation-invariant sector, the level \(n\) of spin
\(n\) above \(A_r\) is exhausted by the holomorphic Virasoro
descendants of the scalar ground line, with usual contravariant
pairing and Ward action on ordinary tests. This is the needed
part of the first scalar family. The homogeneous angular terms
with \((k,m)=(r,2r),(r+1,r+1)\) have no logarithms. A positive
shift with no new homogeneous solution is forced by lower levels,
with no increase in logarithmic degree. These are requirements
on the ordinary expansion and generic descendant spaces. The
radial discreteness theorem \cite{R} alone does not supply them.

\paragraph{Local comparison at four.}
At \(t=1\) we assume the following estimates for each fixed \(r\).
Two \(r\)-point groups are at scales \(\rho\) and one, with a
middle annulus of radii \(R,2R\), \(\rho\ll R\ll1\).
We assume the arm comparison in disjoint marked boxes, with cost
\(O(s^{-d})\) at a site tested to radius \(s\) in normalized units.
The upper bounds for \(r\) distinct traversals of the two annuli
on either side, trimmed by fixed factors, are
\(O((\rho/R)^a)\) and \(O(R^a)\). The bounds multiply with the
site bounds in the buffered comparison. We also assume a local
mass estimate. For each \(\epsilon>0\), failure to find mass
\(\lambda(\epsilon)R^{2-d}\) in the middle annulus on a crossing
cluster has cost at most \(C\epsilon\rho^a\) in the normalized
through event, with the inner factor \(\rho^{rd}\) included.
Here \(\lambda(\epsilon)>0\), and integrated site mass is in the
same normalization as the marked densities. These local estimates
are applied before the inner limit, with fixed \(R\).

\section{Testing the first singular vector}\label{sec:test}

Average independently over the \(r!\) assignments of the names
to \(r\) distinct marks on each side. Call a nonnegative smooth
smear of such an endpoint \(U\). To form \(W\), add a further
mark \(z\) to the \(r\) marks \(Y\) and sum over the name of \(z\).
Exactly \(r!\) of the \((r!)^2\) pairs of assignments agree
when the two sets meet the same \(r\) distinct clusters. For
each agreeing pair the extra sum selects the union of those
clusters, each once. The common factor is \(1/r!\).

Let \(b_t\) be the leading scalar coefficient on \(U,U\), with
\(b_1>0\). Let \(G_t\) denote the coefficient on \(U,W\),
initially before smearing the outer positions. The invariant
ground line is one-dimensional by transitivity, and relabeling
commutes with the descendants. Use \(G=G_1\) in the physical
exterior coordinates. In the rest of this section \(d=1/8\).

\begin{lemma}\label{mass}
On a compact separated patch of \(Y\) away from zero,
\[
 0\le G(z,Y)\le C R^{-d}\quad(R<|z|<2R),\qquad
 \int_{R<|z|<2R} G(z,Y)\,\dd^2z\ \ge c_1R^{2-d},
\]
where the second inequality can be taken after a fixed nonnegative
smear in \(Y\), and the first holds in the density sense.
\end{lemma}
\begin{proof}
Without the extra mark the scalar lower bound and gap give at
least \(c_2\rho^a\) for the normalized event on suitable patches.
All \(r\) distinct clusters must traverse the two trimmed annuli.
With the extra mark, its arm costs \(O(R^{-d})\).
The two traversal costs multiply to \(O(\rho^a)\), and the
factor \(\rho^{rd}\) pays for the inner marks. This proves the
upper bound upon taking the leading coefficient.
For the integral, insertion of \(z\) measures exactly the total
through mass in the annulus by the assignment count above.
Choose \(\epsilon\) with \(C\epsilon<c_2/2\) in the local mass
estimate. On the retained event one obtains at least
\(\lambda(\epsilon)R^{2-d}\). Take the mesh limit at fixed
\(\rho,R\), then the rotationally averaged leading term as
\(\rho\downarrow0\). Positive smooth majorants of the annular
indicator allow the same lower bound on a slightly enlarged
annulus, or one can first take a strictly smaller middle annulus
with fixed buffers.
\end{proof}

At \(c=1\) the chiral weight \(g=a/2=r^2/4\) first has a
singular vector at level \(n=r+1\). Indeed the Kac zeros here
have \(|u-v|=r\), with minimum \(uv=n\).
The kernel at that level is one-dimensional by uniqueness of the
singular vector and the absence of an earlier kernel. In a fixed
ordered descendant basis write its column as \(S\), normalizing
the coefficient of \(L_{-1}^n\) to one. The ordered-composition
formula \cite[eqs.~(15)--(16)]{K} gives at \(t=1\) the coefficient
of the word associated to \(j_1+\cdots+j_l=n\) as
\[
 (-1)^{n-l}\prod_{k\in\{1,\ldots,n-1\}\setminus
     \{j_1,j_1+j_2,\ldots,j_1+\cdots+j_{l-1}\}} k(n-k).
\]
One can evaluate this formula before ordering the words.

Let \(F_t(W)\) be the column of the pairings of the level \(n\)
descendants of the ground of \(U\) with \(W\), computed by the
transposed positive Ward operators on \(G_t\). At \(t=1\) use
the differential expression itself. In physical coordinates the
contribution from one exterior site \(w\) to the operator of
index \(j\) is
\[
          D_j(w)=w^{-j}\big((j-1)/16-w\partial_w\big).
\]
Sum over all exterior sites. All derivatives are distributional.

\begin{proposition}\label{nonzero}
There is a fixed smooth separated test \(W\) with
\begin{equation}\label{coupling}
                         f=S^\top F_1(W)\ne0 .
\end{equation}
\end{proposition}
\begin{proof}
Suppose the singular polynomial annihilates \(G\). Insert a smooth
cutoff in \(z\) equal to one near zero and supported below half the
minimum modulus of the \(Y\) patch. Set \(z=Rw\) and multiply the
equation by \(R^{n+d}\). The terms acting only at \(z\) give
the polynomial in \(D_j(w)\) applied to \(R^d G(Rw,Y)\).
A term with an operator acting on \(Y\) gains a positive power of
\(R\) after smearing by parts. Lemma~\ref{mass} controls all
the resulting compact annular tests.

Average in \(-\log R\) from a fixed time to \(L\). On each compact
annulus commutators with the cutoff affect only a bounded initial
interval. Take a weak limit on compact annuli by diagonal selection.
The mass lower bound, tested with a smooth majorant, gives a
nonzero positive limit after the fixed \(Y\) smear. A fixed shift
of the averaging interval costs \(O(1/L)\), so the limit is
homogeneous of degree \(-d\). All words have spin \(n\).
Rotation averaging therefore gives a solution proportional to
\(|w|^{-d}\) with positive constant.

On \(w^{-b}|w|^{-d}\), for an integer \(b\ge0\), the operator
\(D_j(w)\) adds \(j\) to the inverse power and multiplies by
\(b+j/16\). Multiply the polynomial evaluation by \(16^n\).
Every word of length less than \(n\) now contributes an integer
divisible by \(16\). The all-ones term contributes
\(\prod_{b=0}^{n-1}(16b+1)\), congruent to one modulo \(16\).
This contradiction proves nonvanishing.

Dilate the entire final exterior patch by one large \(s>0\)
before inverting. The ground scales by \(s^{-a-(r+1)d}\)
and every word by a further \(s^{-n}\). The nonzero result
therefore persists. Absorb the reciprocal chart weights and
Jacobians into the test, which can now be held fixed.
\end{proof}

\section{A group of three rates}\label{sec:limit}

We include the continuity argument to distinguish a group limit
from continuity of individual residues.

\begin{lemma}[Continuity of a group of rates]\label{cont}
Let \(f_\eta(T)\) be a tested angular coefficient with an
all-order expansion in locally finite real rates and polynomial
factors. Assume bounded samples \(f_\eta(jb)\) at a fixed step \(b>0\),
continuous at \(\eta_0\) for each \(j\). Suppose on each fixed disc
the generating functions \(U_\eta(z)=\sum_{j\ge0}f_\eta(jb)z^j\)
have polynomial denominators of uniformly bounded degree, normalized
to maximum coefficient one, with locally uniformly bounded holomorphic
numerators. For a group of poles separated from the rest by a common
open annulus about the limiting pole, its total contribution at each
grid time converges to the corresponding contribution at \(\eta_0\).
\end{lemma}
\begin{proof}
Along any sequence pass to convergent denominators and locally
convergent numerators. The limiting denominator is nonzero as a
polynomial. On \(|z|<1\) the bounded samples identify the quotient
by dominated convergence, hence throughout by meromorphic continuation.
Choose the circle in the separating annulus avoiding limiting roots
and zero, enclosing just the group. The negative contour integral
of \(U_\eta(z)z^{-j-1}\,\dd z/(2\pi\ii)\) gives its contribution at
\(jb\). Indeed a term \(T^k\exp(-aT)\) yields the corresponding
derivative of the geometric series with pole at \(\exp(ab)\).
Truncation beyond the circle leaves a holomorphic remainder. Uniform
convergence on the circle proves the claim. The limit is independent
of the extracted subsequence.
\end{proof}

Here is a sufficient positive-time bound for the denominator condition.
For all \(l\ge1,n\ge1\), require each \(l\)-row minor of
\(\big(f_\eta((n+i+j)b)\big)_{i\ge0,\,0\le j<l}\)
to have modulus at most \(D^l(B/\sqrt l)^{(n-1)l}\) with common
\(D,B\). Given a desired disc, choose a larger radius \(R\) and
\(l\) with \(\theta R<1\), \(\theta=B/\sqrt l\).
Choose rows attaining at least half the supremum of the determinant.
Cramer's rule bounds the coordinates of every row in this basis by
two. The smallest singular value is at most the geometric mean of
all singular values. Thus a vector of maximum coordinate one pairs
with every row to order \(O_l(D\theta^{n-1})\). If all minors
vanish use a common kernel vector.

Reverse this vector into the coefficients of a polynomial \(Q_n\)
of degree at most \(l-1\). Truncate \(Q_n U_\eta\) before degree
\(n+l-1\) to obtain \(P_n\). The tail coefficients satisfy the
preceding bound. Hence \(P_{n+1}Q_n-P_n Q_{n+1}\) starts at
degree \(n+l-1\), has only \(O(l)\) possible terms, and is
\(O_{l,R}((\theta R)^n)\) on \(|z|\le R\). Between the desired
radius and \(R\) choose a circle avoiding every root modulus of
\(Q_n\) by at least \(\delta/(1+n)^2\) for all \(n\), possible by
summability for small fixed \(\delta>0\). Factoring each polynomial
and using its normalization gives a lower bound
\(c(1+n)^{-2(l-1)}\) there. The ratios \(P_n/Q_n\) are uniformly
bounded on that circle by telescoping. The polynomials \(P_n\)
are thus bounded inside by the maximum principle. Subsequence limits
of \(P_n,Q_n\) give the stated representation by agreement of
Taylor coefficients. The estimates are uniform even though the
chosen circle may vary.

For spin \(n\) near \(a+n\) there are only three possible rates,
\[
 \alpha=A_r+n,\qquad \beta=A_r+2t+r-1,\qquad
 \gamma=A_{r+1}+t/2 .
\]
In fact at \(k=r,t=1\), \eqref{list} requires
\(m^2/(2r^2)\) integral, hence \(m=2rj'\) for integral \(j'\).
The spin budget leaves only \(0,2r\). At \(k=r+1\) only
half a unit remains, forcing zero shift and \(m=n\).
Higher counts cost too much. At generic parameters the first
rate has the stated descendant basis. The second starts at spin
\(2r\) and takes \(r-1\) antiholomorphic steps with no further
homogeneous ambiguity. The third is unshifted. Thus these three
terms have no logarithms away from the collision. A missing
coefficient is allowed.

Let \(K_n(t)\) be the level \(n\) chiral Gram matrix at highest
weight \(A_r(t)/2\) with highest vector of norm one. The coefficient
at \(\alpha\) on \(W,W\) is
\[
                 X_t=F_t(W)^\top K_n(t)^{-1} F_t(W)/b_t .
\]
This is resolution of the identity in the stated generic basis.
The scalar ground pole is simple and isolated, so
Lemma~\ref{cont} applied also to derivative tests gives
\(b_t\to b_1,\ F_t(W)\to F_1(W)\).

Write \(e=t-1\). For
\(h_{u,v}=((ut-v)^2-(t-1)^2)/(4t)\), the two Kac differences
at \((1,n),(n,1)\) are \(re/2+O(e^2)\) and
\(-r(r+1)e/2+O(e^2)\). Both occur once in the determinant.
All other factors stay nonzero. Since the limiting matrix has
corank one its adjugate is a nonzero multiple of \(SS^\top\).
Consequently
\begin{equation}\label{residue}
     \lim_{t\downarrow1} e^2 K_n(t)^{-1}=\lambda_r SS^\top,
 \qquad \lambda_r\ne0,\qquad
     \lim_{t\downarrow1}e^2 X_t=\lambda_r f^2/b_1 .
\end{equation}

For \(E(x)=\exp(-xT)\) use the Newton divided-difference basis
\(E(\gamma), E[\beta,\gamma], E[\alpha,\beta,\gamma]\).
The coefficient of the last column in the group is exactly
\((\alpha-\beta)(\alpha-\gamma)X_t\). The columns tend to
\(E(a+n)\) times \(1,-T,T^2/2\), respectively. Three distinct
samples determine the limiting coefficients by an invertible
Vandermonde matrix. By Lemma~\ref{cont} the endpoint polynomial
agrees with this quadratic on all grid times. Since
\[
 \beta-\alpha=2e,\qquad
 \gamma-\alpha=(2r+1)/(2t)+t/2-r-1=-re+O(e^2),
\]
its quadratic coefficient is \(-r\lambda_r f^2/b_1\ne0\).
A nonzero finite sum of assignment tests contains a nonzero
individual term. After removing the exponential, two successive
nonzero-step differences of the quadratic give a nonzero constant.
Thus time translation detects a chain of length at least three.

\section{The six-site normalization}

At \(r=2\) the ground already has rank one before averaging.
Choose one assignment \(A,A,B\) on the three marks with nonzero
singular pairing, possible by linearity, and use it on both sides.
In the ordered basis \(L_{-1}^3,L_{-2}L_{-1},L_{-3}\) the
matrix at \(g=A_2/2\) is
\[
 \begin{pmatrix}
 6(2g)(2g+1)(2g+2)&(18g+6)2g&24g\\
 (18g+6)2g&(4g+c/2+4)2g&10g\\
 24g&10g&6g+2c
 \end{pmatrix}.
\]
Its adjugate at \(g=c=1\) is \(36SS^\top\), with
\(S=(1,-4,2)^\top\). Its determinant is
\(2304g^2\prod_{(u,v)}(g-h_{u,v})\) over \((1,2),(2,1),(1,3),(3,1)\).
The first two factors tend to \(3/4\), and the other two are
\(e+O(e^2)\) and \(-3e+O(e^2)\). Thus
\(\lambda_2=-1/108\), giving \(f^2/(54b_1)\).
The square here is bilinear and refers to a single Fourier
coefficient. This completes the proof of Theorem~\ref{main}.

\section*{AI assistance}
AI tools assisted with developing and checking the mathematical
arguments and with drafting and editing this manuscript. The checks
by AI agents were informal.

\end{document}